\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm,top=26mm,bottom=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,pdfusetitle]{hyperref}

\theoremstyle{remark}

\newcommand{\F}{\mathcal F}
\newcommand{\D}{\mathcal D}
\newcommand{\E}{\mathbb E}

\author{Andres Aguilera\\[2pt]{\small Independent Researcher \quad $\cdot$ \quad \href{https://orcid.org/0009-0006-3160-0684}{ORCID 0009-0006-3160-0684}}}
\date{}
\hypersetup{pdfauthor={Andres Aguilera}}
\newcommand{\PP}{\mathbb P}
\newcommand{\HH}{\mathcal H}
\newcommand{\kl}[2]{D(#1\Vert #2)}
\newcommand{\minor}[1]{\par\medskip\noindent\textbf{#1}\enspace}
\newcommand{\eqn}[1]{\textup{(#1)}}

\title{Sharp element frequencies in union-closed families with weights at least 1.41}
\begin{document}
\maketitle
\begin{abstract}
Weight each member of a finite union-closed family with nonempty union by the product of its element weights times a positive increasing factor. If every element weight is at least 1.41, some element has weighted frequency at least its frequency in the corresponding product measure. The inequality is strict for some element unless the family is a power set and the factor is constant. This answers Question 7.1 of Bogdan Dumitru. The proof uses a finite rational certificate. The unweighted conjecture of Frankl remains open.
\end{abstract}

\noindent
Dumitru \cite[Question 7.1]{D} asks whether element weights of at least
$1.5$ suffice when there is no additional factor on the members. We
prove a stronger bound by coupling two encodings in opposite coordinate
orders and measuring the information carried by a random subset of the
unforced coordinates.
\section{The frequency inequality}
\noindent\textbf{Theorem.}
\emph{Let $\F$ be a finite union-closed family of finite sets with
$I=\bigcup\F\ne\varnothing$. Suppose $s_i\ge 141/100$ for each $i\in I$
and $v\colon\F\to(0,\infty)$ satisfies $v(A)\le v(B)$ whenever
$A\subseteq B$. Put $w(B)=v(B)\prod_{i\in B}s_i$. Then some $i\in I$ satisfies}
\[
 \sum_{\substack{B\in\F\\i\in B}} w(B)
 \ \ge\ \frac{s_i}{1+s_i}\sum_{B\in\F} w(B).                  \tag{1}
\]
\emph{Some inequality is strict unless $\F=2^I$ and $v$ is constant.
In that case all inequalities are equalities.}

Aguilera \cite{A} proved this result starting at the positive solution of
$\ln(1+s)=(1+s)\ln(1+1/s)$, approximately $2.29316$. Dumitru
\cite{D} lowered the sufficient threshold to just below $1.55$ and asked
about $1.5$ for $v=1$. The full cube shows that the share in \eqn{1} is sharp. The lower limit $1.41$ on the weights is a
sufficient condition. Phan's conjecture \cite{P} asks for all $s_i\ge1$ when $v=1$.
Frankl's conjecture, the case $s_i=1$ and $v=1$, remains open.

\minor{Conventions.}
All logarithms are natural. Write $h$ for binary entropy, with $0\ln0=0$,
and $\kl{x}{y}$ for the relative entropy of Bernoulli laws of parameters
$x,y$. We identify sets with their indicator vectors. Define
\[
 q_i=\frac1{1+s_i},\quad p_i=1-q_i,\quad
 L_i=-\ln p_i,\quad \ell_i=-\ln q_i,\quad A_i(u)=h(u)-u\ln s_i .
\]
On $[0,q_i]$, $A_i$ is increasing and concave, with endpoints $0,L_i$.
For any random set $U$ on $I$ define
\[
 B(U)=H(U)-\sum_i \PP(U_i=1)\ln s_i .
\]
In any reading order the chain rule gives $B(U)=\sum_i\E A_i(a_i)$,
where $a_i$ is the probability of a one given the earlier bits.

\section{Encoding a closed set}

\noindent
Pass to $\D=\{I\setminus B:B\in\F\}$. This family contains the empty set
and is closed under intersections. Choose $X$ in $\D$ with mass
$Z^{-1}\omega(x)\prod_i s_i^{-x_i}$, where $\omega(x)=v(I\setminus x)$
is decreasing and $Z$ is the normalizer. We assume throughout that
\[
                       \PP(X_i=1)\ge q_i\quad (i\in I).            \tag{2}
\]
We will show that this forces the exceptional case in the theorem.
On the down-set $\HH=\{y:y\subseteq x\text{ for some }x\in\D\}$ write
$C(y)$ for the intersection of the members of $\D$ containing $y$.

\minor{The encoding of Aguilera \cite{A}.}
Fix a generation order. At step $i$ take $Y_i=X_i$ unless
$i\in C(Y_{<i}\cup X_{>i})$, in which case use a fresh Bernoulli bit
of mean $q_i$. At each step the closure of the generated prefix
together with the remaining part of $X$ stays equal to $X$. Indeed, a bit
can be removed only if it is forced by the other bits. Thus $X=C(Y)$.
For $y\in\HH$ put
\[
       G_i(y)={\bf1}\{i\in C(y_{<i}\cup C(y)_{>i})\}.
\]
Each $G_i$ is increasing and $G_i(\varnothing)=0$. Write $G(y)$ for the
set of coordinates with $G_i(y)=1$. For any $y\in\HH$ and $x=C(y)$, every
bit in $x\setminus y$ is forced when generating $y$ from $x$, since the set
to which closure is applied contains $y$. This proves that $y$ is attainable
and identifies all the required coin outcomes. In a forced coordinate the
two weights $s_i^{-1}p_i$ and $s_i^{-1}q_i$ are $q_i$ and $q_i/s_i$.
Hence the law $P$ of $Y$ is
\[
 P(y)=Z^{-1}{\bf1}_{\HH}(y)\,\omega(C(y))
                   \prod_i\left(s_i^{-y_i}\exp[-\ell_iG_i(y)]\right).          \tag{3}
\]
Its density relative to the product law with parameters $q_i$ is decreasing.
Comparing the two sections at $i$ and summing over any unrevealed bits
shows that the probability of $Y_i=1$ given any subset of the other bits
is at most $q_i$ on histories of positive mass.

Put $r_i=\PP(Y_i=1)$, $c_i=\E G_i(Y)$ and $d_i=1-r_i/q_i$. The fresh coin
gives $\PP(X_i=1)=r_i+p_i c_i$ and $r_i\ge q_i c_i$. The empty word has
positive mass. Together with \eqn{2} this gives
\[
             0\le c_i<1,\qquad 0\le d_i\le\min(s_i c_i,1-c_i).    \tag{4}
\]

\minor{A variational inequality.}
If $W$ can be coupled below a word of law $P$ then
\[
 B(Y)-\sum_i\ell_i c_i\ \ge\ B(W)-\sum_i\ell_i\E G_i(W).           \tag{5}
\]
Indeed, adding $\E\ln\omega(C(\cdot))$ on both sides for the respective
laws gives $\ln Z$ on the left and a lower bound for it on the right, by
nonnegativity of relative entropy against \eqn{3}. The term added on the
right is at least the one added on the left.

\section{Reading the two inputs in opposite orders}
\noindent\textbf{Lemma 1.}
\emph{Let $U,V$ have prescribed laws on the cube. For an order of the
coordinates, suppose}
\[
 a_i=\PP(U_i=1\mid U_{>i})\le q_i,\qquad
 b_i=\PP(V_i=1\mid V_{<i})\le q_i .
\]
\emph{There is a joint law with these marginals and $W\subseteq U\cap V$
such that}
\[
 B(W)\ \ge\ \sum_i \E_{\rm ind}\min\{A_i(a_i),A_i(b_i)\}
       \ \ge\ \sum_i\frac{\E A_i(a_i)\,\E A_i(b_i)}{L_i}.          \tag{6}
\]
\emph{The first expectation uses independent histories from the two input
laws. The order can differ from the generation order.}

\begin{proof}
The possible laws of $W$ are precisely those stochastically dominated by
both inputs. Indeed, two couplings by inclusion can be joined conditional
on $W$. By finite bipartite flow the constraints for each domination are
the mass inequalities on all up-sets. Thus the maximum of $B(W)$ equals
the infimum, over positive decreasing functions $f,g$, of
\[
 \ln\sum_w f(w)g(w)\prod_i s_i^{-w_i}
                      -\E\ln f(U)-\E\ln g(V).                       \tag{7}
\]
To see this, penalize the excess mass on each up-set by a nonnegative
multiplier. With multipliers bounded by $K$, convex minimax interchanges
maximization over the simplex and minimization over the multipliers.
The maximum for fixed multipliers is given by the entropy variational
formula. As $K\to\infty$ limit points of maximizing laws are feasible
since $B$ is bounded and the empty set is feasible. Negated sums of these
multiples of up-set indicators give all decreasing log functions up to
constants, by their level sets.

We bound \eqn{7} by induction from the empty word. We may assume full
support by mixing each input with a vanishing amount of the product law.
The conditional bounds persist and the averaged terms converge. Put
$b=\PP(V_1=1)$. For a suffix $u$ set $C_0=f(0,u)$, $C_1=f(1,u)/s_1$ and
\[
 R_0=\min\{C_0/(1-b),C_0+C_1\},\qquad R_1=\max\{C_1/b,C_0+C_1\}.
\]
Both functions decrease in $u$, $R_0\le R_1$ and $\sum_j C_j/R_j=1$.
For any suffix $v$,
$\sum_j C_j g(j,v)\ge (1-b)R_0g(0,v)+bR_1g(1,v)$.
If $C_1/(C_0+C_1)\le b$ this uses $g(0,v)\ge g(1,v)$, and otherwise
equality holds. With $a=\PP(U_1=1\mid U_{>1}=u)$ the entropy inequality
for the probabilities $C_j/R_j$ tested at $\min(a,b)$ gives
\[
 (1-b)\ln R_0+b\ln R_1
 \ \ge\ (1-a)\ln f(0,u)+a\ln f(1,u)+A_1(\min(a,b)).
\]
Here we increased the mean on the left to $b$ and decreased the expected
log of $f$ on the right by using mean $a$.

Sum over the first bit in \eqn{7}, use the comparison at $u=v$ and then
concavity of the log with weights $1-b,b$. In branch $j$ apply induction
to $R_j,g(j,\cdot)$ with the marginal of $U_{>1}$ and the law of $V_{>1}$
given $V_1=j$. The $U$ forecasts use only suffixes, so they are unchanged
in both branches. Averaging the last display supplies the first summand.
Finally $\min(x,y)\ge xy/L_i$ for $x,y\in[0,L_i]$.
\end{proof}

\section{The information in a random mask}
\noindent
Given $Y$, form a mask $M$ by marking each $i\notin G(Y)$ independently
with probability $p_i$. No forced coordinate is marked. Given $M=m$, the law of $Y$ on $\HH$ is proportional to
\[
      {\bf1}\{m\cap G(y)=\varnothing\}\,\omega(C(y))\prod_i s_i^{-y_i}.
                                                                     \tag{8}
\]
For an unmarked coordinate the cost $q_i$ is paid either in \eqn{3} or
in the mask, whatever the value of $G_i$. Thus the conditional density
relative to the product is again decreasing.

At each value $m$, apply Lemma 1 to $U$ of law $P$ and $V$ of law
$P(\cdot\mid M=m)$, identifying $V$ with $Y$ in this joint law.
In particular $U$ is independent of $M$, $W\subseteq U\cap Y$ and
$M\cap G(W)=\varnothing$. Use an arbitrary order to read the mask and set
\[
 t_i=\PP(G_i(Y)=1\mid M_{<i}),\qquad
 z_i=\PP(M_i=0\mid M_{<i})=q_i+p_i t_i .
\]
For each history let an auxiliary mask law $\rho$ give probability
$b_i\in[q_i,1]$ to a zero, so $\rho(M_i=0\mid M_{<i})=b_i$.
Write $\lambda_i(m)={\bf1}\{m_i=0\}\ln(b_i/q_i)$ using the history of $m$.
For any $w\in\HH$,
\[
 \sum_{m\cap G(w)=\varnothing}
     \rho(m)\exp\left(-\sum_i\lambda_i(m)G_i(w)\right)
       =\exp\left(-\sum_i\ell_iG_i(w)\right).                     \tag{9}
\]
Indeed, summing backwards, an unrestricted bit contributes one and a
required zero contributes $b_i\exp(-\ln(b_i/q_i))=q_i$ in every history.

Take logs in \eqn{9} and use the law of $M$ given $W=w$ in the log-sum
inequality. With $\mu_w=\mathcal L(M\mid W=w)$ this gives
\[
 -\sum_i \ell_i G_i(w)
 \ge H(\mu_w)+\E_{\mu_w}\left[\ln\rho(M)-\sum_i\lambda_i(M)G_i(w)\right].
\]
The rule on a null prefix may be chosen arbitrarily. One may first take
$b_i<1$ and then pass to a limit. After averaging, \eqn{5} and
$H(W)+H(M\mid W)=H(W\mid M)+H(M)$ give
\[
 B(Y)-\sum_i\ell_i c_i
 \ge \E B(W\mid M)-D(\mathcal L(M)\Vert\rho)
                              -\sum_i\E[\lambda_i(M)G_i(W)] .       \tag{10}
\]
Here $\E B(W\mid M)$ averages the functional over the mask branches.
The divergence is $\sum_i\E\kl{z_i}{b_i}$. Since $\lambda_i\ge0$ and
$G_i(W)\le G_i(U)$, independence of $U,M$ bounds the last cost by
$\sum_i c_i\E[z_i\ln(b_i/q_i)]$.

\minor{Optimizing each history.}
Omit the subscript $i$ and put $z=q+pt$. Define
\begin{align*}
 J_s(t)&=h(z)-(1-t)h(q),\\
 F_{s,c}(t)&=\ell t-\min_{q\le b\le1}\{\kl{z}{b}+cz\ln(b/q)\}.
\end{align*}
The minimizer is $\max\{q,z(1-c)/(1-cz)\}$, by differentiation, with
endpoints by continuity. Since $\E t_i=c_i$ and the mask bits are
independent given $Y$, we obtain
\[
 \sum_i\E J_{s_i}(t_i)=I(Y;M),\qquad
 \sum_i\E F_{s_i,c_i}(t_i)\le B(Y)-\E B(W\mid M).                 \tag{11}
\]

\section{Charging the information in both orders}
\noindent
Apply \eqn{11} twice, reversing the input reading orders the second time.
The mask and its reading order stay fixed. For coordinate $i$ let $m_i,m_i'$
denote $\E A_i(a_i)/L_i$ for the law $P$ in the two orders. Let $u_i,u_i'$
be the respective decreases in these quantities from adding $M$ to each history. The chain rule in both orders gives
\[
 \sum_i L_i m_i=\sum_i L_i m_i'=B(Y),\qquad
 \sum_i L_i u_i=\sum_i L_i u_i'=I(Y;M).                             \tag{12}
\]
The linear frequency terms cancel in the decreases. By Jensen's
inequality, \eqn{8}, and the chord of $A_i$ on $[0,q_i]$, we have
\[
  1-d_i\le m_i-u_i\le m_i\le A_i(r_i)/L_i,
\]
and likewise for the primed quantities. Indeed, the chord has value
$L_i a/q_i$ at a forecast $a$, and the average forecast is $r_i$.

Using the last bound in \eqn{6} conditionally, one input contributes
$m_i$ in every mask branch and the other contributes $m_i'-u_i'$ on
average. The reversed application interchanges the primes. Thus
\[
 \sum_i\E F_{s_i,c_i}(t_i)
 \le\sum_i L_i\left(\frac{m_i+m_i'}2-m_i m_i'
                      +\frac{m_i u_i'+m_i'u_i}{2}\right).          \tag{13}
\]
Choose the same $\gamma=7/50$ for every coordinate. Subtract
$\gamma I(Y;M)$ on both sides using \eqn{11} and \eqn{12}. On the right
this subtracts $\gamma L_i(u_i+u_i')/2$ in coordinate $i$. To bound the
result above, drop indices and decrease the coefficient $\gamma$ in this
subtraction to $\alpha=\min(\gamma,d,1-d)$. The coefficients of $u,u'$
are now nonnegative. Replace $u,u'$ by their upper bounds $m-(1-d)$ and
$m'-(1-d)$, respectively. The product $mm'$ cancels and we obtain
\[
 L\left((d-\alpha)\frac{m+m'}2+\alpha(1-d)\right)
 \le N_s(d):=(d-\alpha) A(q(1-d))+\alpha(1-d)L .
\]
Consequently, for $W_{s,c}(t):=F_{s,c}(t)-\gamma J_s(t)$,
\[
                     \sum_i\E W_{s_i,c_i}(t_i)\le\sum_i N_{s_i}(d_i).
                                                                     \tag{14}
\]

\minor{Lemma 2.}
\emph{If $s\ge141/100$, $0<c<1$ and $0\le d\le\min(sc,1-c)$, then}
\[
                   N_s(d)<c\inf_{0<t\le1} W_{s,c}(t)/t .           \tag{15}
\]

\minor{Conclusion of the theorem.}
By \eqn{4}, Lemma 2 and $\E t_i=c_i$, every coordinate with $c_i>0$
would contribute strictly more on the left of \eqn{14}. When $c_i=0$,
$d_i=t_i=0$ almost surely and both contributions vanish. Thus all
$c_i=d_i=0$. Every forecast bounded by $q_i$ now has mean $q_i$ and
equals $q_i$ almost surely. Therefore $P$ is the product law with full
support. No $G_i$ ever fires, so $X=Y$, $\D=2^I$ and \eqn{3} forces
$\omega$ to be constant. The converse follows by summing product weights.

\section{Proof of Lemma 2. The mask variable}
\noindent
Write $z=q+pt$ and $\omega_*=\max(1-t,1-cz)$. Substituting the
minimizer from Section 4 gives
\[
 W_{s,c}(t)=(1-\gamma)J_s(t)
           +\omega_* D\left(\frac{p(1-t)}{\omega_*}\,\middle\Vert\,p\right).
                                                                     \tag{16}
\]
Indeed, if $t\le cz$ the minimizer is $q$ and
$\kl{z}{q}=\ell t-J_s(t)$. Otherwise expand the divergence at
$b=z(1-c)/(1-cz)$. This gives the second branch
\[
 W_{s,c}(t)=\ell t-cz\ln(z/q)+z(1-c)\ln(1-c)
            -(1-cz)\ln(1-cz)-\gamma J_s(t).                        \tag{17}
\]

\minor{Monotonicity.}
For fixed $t$, $W$ increases with $s$ and decreases with $c$, in the
weak sense. First, $J_s(t)$ is the mutual information between a
Bernoulli input of mean $t$ and a mark made with probability $p$ on
a zero input only. Decreasing $p$ amounts to independently thinning
the marks, so the information cannot increase. At fixed $p$ the derivative
of the second term of \eqn{16} with respect to $\omega_*$ is
\[
             \ln\left(\frac{1-p(1-t)/\omega_*}{q}\right)\ge0 .
\]
Also $\omega_*$ increases with $p$ and decreases with $c$. At fixed
$\omega_*$, thinning both Bernoulli laws by the same factor proves
monotonicity in $p$ by data processing for relative entropy.

\minor{Curvature.}
Up to $t_0=qc/(1-pc)$, $W=(1-\gamma)J_s$ is concave. The first
derivatives agree at the join, since the extra term in \eqn{16}
vanishes there with derivative zero. On the second branch
\[
 W''(t)=\frac{p^2}{z}\left(\frac{\gamma}{1-z}-\frac c{1-cz}\right).
\]
In particular $F$ is concave by taking $\gamma=0$, with endpoints
$0,\ell(1-c)$. As $F\ge J_s$, this proves the useful estimate
\[
                    W_{s,c}(t)\ge(1-\gamma)\ell(1-c)t .             \tag{18}
\]
For our chosen $\gamma$, $W$ is concave up to $\tau$ and convex thereafter,
where
\[
   \tau=\max\left\{t_0,\ \frac{(c-\gamma)/(c(1-\gamma))-q}{p}\right\},
                   \qquad 0<\tau<1 .
\]
Take any $a\in[\tau,1)$ and write $B_a(t)=W(a)+(t-a)W'(a)$.
Convexity gives $W\ge B_a$ on $[\tau,1]$. The minimum of $B_a(t)/t$
on this interval is at an endpoint. Before $\tau$, concavity and $W(0)=0$
give $W(t)/t\ge W(\tau)/\tau$. Hence a single line bounds the entire range,
\[
          \inf_{0<t\le1}\frac{W(t)}t
                 \ \ge\ \min\{B_a(\tau)/\tau,B_a(1)\}.              \tag{19}
\]

\section{Proof of Lemma 2. The parameter domain}
\noindent
Always $N_s(d)\le dL$, since $A(q(1-d))\le L$. Use \eqn{18} first.
For $s\ge3$, the constraint on $d$ gives
$d\le(1+s)c(1-c)$ by splitting at $c=1/(1+s)$. Now
$(1+s)L<(1-\gamma)\ell$ at $3$, and the left side decreases while
the right side increases. For $c\ge3/4$, use $d\le1-c$ and
$L<(3/4)(1-\gamma)\ell$ starting at $s=141/100$.

If $c\le1/25$ and $s\le3$ then $d\le sc<\gamma$, so that
$N_s(d)=d(1-d)L\le s c(1-c)L$ by monotonicity up to $sc$.
The difference $(1-\gamma)\ell-sL$ is positive at $141/100$ and its
derivative is $(2-\gamma)/(1+s)-L>0$, since
$(2-\gamma)/(1+s)>1/s>L$ on this range. All three initial comparisons
are included in the verification.

\minor{Bounding $N$.}
Cover the remaining rectangle
$[141/100,3]\times[1/25,3/4]$ by closed boxes. In a box
$[s,u]\times[a,b]$ the deficit lies in $[0,D_*]$, where
\[
           D_*=\min\{ub,1-a,u/(1+u)\}\le3/4 .
\]
Indeed, for each $(s',c)\in[s,u]\times[a,b]$ we have $s'c\le ub$ throughout the box and $1-c\le1-a$. The third bound is the maximum of $\min(uc,1-c)$. For fixed $d$,
$N_s(d)$ decreases with $s$, since $L$ decreases and $A(q(1-d))$
decreases both through its argument and through the term $-x\ln s$.
Thus use the lower endpoint $s$.

For $d\le\gamma$, $N_s(d)=d(1-d)L$ is increasing. If $D_*>\gamma$,
then on $[\gamma,D_*]$ we have $\alpha=\gamma$ and
\[
          N_s(d)=d(1-\gamma)L-(d-\gamma)\kl{q(1-d)}{q}.            \tag{20}
\]
To get \eqn{20}, use $A(r)=L-\kl{r}{q}$ and $r=q(1-d)$. The
relative entropy here is convex in $d$ and has its minimum at $0$. The
subtracted product is convex, as both factors are nonnegative, increasing
and convex. An upper bound for all $d\le D_*$ is therefore
the larger endpoint value of the tangent to \eqn{20} at any point in
$[\gamma,D_*]$. Its value at $\gamma$ also covers the smaller deficits.

\minor{Acceptance test.}
Compare this upper bound, or $D_*(1-D_*)L$ when $D_*\le\gamma$, with
\[
 (1-\gamma)\ell \min\{a(1-a),b(1-b)\},\qquad
                  a\min\{B_x(\tau)/\tau,B_x(1)\}.                 \tag{21}
\]
The second expression uses the parameters $s,b$ and any $x\in[\tau,1)$.
A strict inequality below either number proves \eqn{15} on the box by
\eqn{18}, or by monotonicity and \eqn{19}, respectively. In the latter
case the tested lower bound is positive. If both tests fail, bisect the
first interval when $(u-s)b>(b-a)s$ and the second otherwise. Recurse on
both closed halves. The calculation in Section 8 verifies termination
with strict inequalities on every leaf.

\clearpage
\section{Exact verification and scope}
\noindent
The accompanying program \texttt{anc/support.py} implements
Sections 6 and 7. It uses floating point only to suggest points of
tangency. Each point is converted to a rational and checked for interval
membership. All comparisons that certify a box use rational arithmetic.

For clarity, the tangent to \eqn{17} at $x$ is obtained by expanding the
entropy and replacing $z$ by $q+px$ \emph{inside} logarithms only. The
nonlogarithmic derivative terms cancel. In \eqn{20}, at a point $x$
put $r=q(1-x)$ and $k=\kl{r}{q}$. The tangent at $x$ takes the value
\[
 d(1-\gamma)L-(d-\gamma)k
             -(d-x)(x-\gamma)q\ln\frac{q(1-r)}{pr}
\]
at $d$. Thus every comparison is linear in logarithms of positive rationals.

Write each argument as $2^j y$ with $1\le y<2$. For $y$ and for $2$,
set $z=(y-1)/(y+1)\le1/3$. Evaluate the first 30 terms of
$\ln y=\sum_{k\ge0}2z^{2k+1}/(2k+1)$, rounding each term down to a
multiple of $2^{-78}$ by integer division. The tail is at most
$2\cdot3^{-61}/(61(1-1/9))<2^{-78}$. Adding $31\cdot 2^{-78}$
to the rounded sum gives an upper bound. Coefficient signs, including
the sign of $j$, determine which endpoint to use.

Running \texttt{python3 -B -S anc/support.py} with assertions
enabled certifies 723 boxes, 67 by the first estimate in \eqn{21} and
656 by the second. The maximum depth is 19. This finishes Lemma 2.
\hfill$\square$

\minor{Where the argument loses information at unit weight.}
Set $s=1$, $c=d=t=1/3$. Then $J=h(1/3)-(2/3)\ln 2$ and
$F=J+(7/9)\kl{3/7}{1/2}$. The difference in the wrong direction is
\[
 N_1(1/3)-W_{1,1/3}(1/3)
       =\frac19\ln\frac{7^7}{3^9\,2^5}>0 .
\]
The same difference holds for any $0\le\gamma\le1/3$. Thus changing that
coefficient alone cannot prove the required scalar bound. These parameters
test the relaxation. They do not exhibit a union-closed counterexample.

\minor{Reproducibility.}
A second certificate, \texttt{anc/subdivision.py}, subdivides the last
variable directly. Both programs use the Python standard library.
The proof is computer-assisted and has not been formally verified.
\paragraph{Acknowledgment and license.}
OpenAI Codex assisted with the mathematical arguments, verification programs and writing.
The text was generated primarily with AI. The author takes responsibility
for the paper. This work is distributed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\medskip
\begingroup
\raggedright

\endgroup
\end{document}